\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\MSTitle}{Finding Pfaffian Orientations in Polynomial Time}
\newcommand{\MSDisplayTitle}{{\fontsize{16.4}{20}\selectfont\MSTitle}}
\newcommand{\MSRecord}{Preprint}
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:verification}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb F_2(t)}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}
\newcommand{\cross}{\operatorname{cr}}

\newcommand{\id}{\mathbf 1}
\newcommand{\e}{\mathbf e}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}
\hypersetup{pdfsubject={A deterministic algorithm for Pfaffian orientations},
  pdfkeywords={Pfaffian orientation, perfect matching, deterministic polynomial time,
  polynomial identity testing, Lean 4}}

\begin{document}
\maketitle
\begin{abstract}
In 1963, Kasteleyn showed how to count perfect matchings on planar
lattices using Pfaffians. We resolve the long-standing problem of recognizing
Pfaffian graphs in deterministic polynomial time. Given a finite simple
graph, our algorithm finds a Pfaffian orientation or reports that none
exists. Pant and Singh expressed the wrong-sign polynomial at nonsingular
points as a Tutte determinant times a square. We absorb edge weights into
columns of the inverse Tutte matrix. The factor inside the square then has
degree at most two in a single response matrix of block width two.
Matoya's common center theorem gives one
polynomial-size test set for all orientations. Each failed test yields a
linear equation over the two-element field. At most \(m+2\) such equations
suffice for a graph with \(m\) edges. We prove polynomial bit complexity
and verify both uniform program families in Lean~4.
\end{abstract}
\MSGuide{The key identity is \eqref{eq:columns}. The only common center
parameters used are \(d=2\) and \(h_0\in\{1,2\}\).}

\section{Signs and equations}\label{sec:sign}
An orientation is \emph{Pfaffian} if all perfect matchings have the same
sign in the Pfaffian expansion. Kasteleyn's method~\cite{K,K67} gives such
an orientation for every planar graph and counts perfect matchings via a
determinant. In 1974, Little~\cite[p.~64]{L74} noted that characterizing
Pfaffian graphs remained open. In 1989, Vazirani and Yannakakis~\cite[pp.~180, 184]{VY}
described the complexity of recognition as a long-standing
open problem and reduced it to testing one orientation. Polynomial-time
algorithms followed for bipartite graphs~\cite{McC,RST}. Pant and
Singh~\cite[Theorem~1.1 and Section~5]{PS} placed general recognition in
\(\mathsf{coRP}\) and asked for a deterministic polynomial-time algorithm and a direct
algebraic approach.

\begin{theorem}\label{thm:main}
For every finite simple graph, a deterministic algorithm finds a Pfaffian
orientation or correctly reports that none exists, in time polynomial
in the number of vertices and edges.
\end{theorem}

Fix an order on the \(n\) vertices of \(G=(V,E)\), with \(m=|E|\).
Write \(ij\) for an edge with \(i<j\), and set \(b_{ij}=1\) if it points
from \(j\) to \(i\), and \(0\) otherwise. Let
\(\C=\{(ij,k\ell)\in E^2:i<k<j<\ell\}\). For a perfect matching
\(M\in\M(G)\), let \(\cross(M)\) count its pairs in \(\C\) modulo two.
Its sign is
\[
 (-1)^{\cross(M)+\sum_{e\in M}b_e}.
\]
Indeed, list the endpoint pairs of \(M\) with smaller endpoint first.
Two pairs contribute an odd number of inversions precisely when they
cross. Reversing a pair changes the sign~\cite[Lemma~2.1]{PS}.

Introduce two bits \(\lambda,s\) and write \(u=(\lambda,s,b)\in\F_2^{m+2}\).
We seek a solution with \(\lambda=1\) of the homogeneous system
\begin{equation}\label{eq:rows}
 r_M(u):=\lambda\cross(M)+s+\sum_{e\in M}b_e=0
 \qquad(M\in\M(G)).
\end{equation}
The bit \(s\) specifies the common sign. If there is no perfect matching,
every orientation qualifies. The graph on no vertices has one empty matching.

The six perfect matchings of \(K_{3,3}\) illustrate Little's
obstruction~\cite[Corollary~2, p.~763]{L73}. Order the parts consecutively.
Each edge occurs twice. Crossings are increasing pairs of a permutation
of three letters, so exactly three matchings have odd crossing parity.
Summing the six rows gives \(\lambda=0\).

\newpage
\section{Weighted inverse columns}\label{sec:columns}
Work over \(F=\K\). For \(x\in F^E\), let \(T(x)\) be the symmetric
zero-diagonal Tutte matrix~\cite{T} with entries \(x_e\) on the edges and zero
elsewhere. Put \(D(x)=\det T(x)\) and use the formulas
\begin{equation}\label{eq:det}
 D(x)=\sum_{M\in\M(G)}x_M^2,\qquad
 P_u(x)=\sum_{M\in\M(G)}r_M(u)x_M^2,\qquad
 x_M=\prod_{e\in M}x_e.
\end{equation}
Pairing permutations with their inverses in the determinant proves the
first equality. Only fixed-point-free involutions along edges contribute. At the indicator \(\id_M\) of any perfect matching, we have
\(D(\id_M)=1\) and \(P_u(\id_M)=r_M(u)\).

Write \(\Delta_e D(x)=D(x)+D(x|_{x_e=0})\). This keeps precisely the
terms using \(e\), so we can evaluate
\begin{equation}\label{eq:deletion}
 P_u=sD+\sum_{e\in E}b_e\Delta_e D+
       \lambda\sum_{(e,f)\in\C}\Delta_e\Delta_f D
\end{equation}
at \emph{every} point by polynomially many determinants. When \(D(x)\ne0\),
write \(B=T(x)^{-1}\). The formula of Pant and Singh
\cite[Lemmas~2.3 and~3.4, Eq.~(4)]{PS}, with the coefficients in
\eqref{eq:rows}, gives \(P_u(x)=D(x)Q_u(x)^2\), where
\begin{equation}\label{eq:quadratic}
\begin{aligned}
 Q_u(x)={}&s+\sum_{ij\in E}b_{ij}x_{ij} B_{ij}\\
 &+\lambda\sum_{(ij,k\ell)\in\C} x_{ij}x_{k\ell}
 (B_{ij}B_{k\ell}+B_{ik}B_{j\ell}+B_{i\ell}B_{jk}).
\end{aligned}
\end{equation}
Indeed, marking disjoint edges leaves their squared weights times
the principal minor on the remaining vertices. Jacobi's
identity~\cite{HJ} converts this minor divided by \(D\) to the complementary minor
of \(B\). The matrix \(B=B^{\mathsf T}T(x)B\) is alternating. Its principal minors
of orders two and four are the squares used in \eqref{eq:quadratic},
and squaring is additive.

Fix \(a\) with \(D(a)\ne0\), and put \(A=T(a)^{-1}\).
Concatenate \(U_{ij}=[\e_i,\e_j]\) horizontally and
\(V_{ij}=[\e_j,\e_i]^{\mathsf T}\) vertically into \(U,V\). Set
\[
 X(y)=\operatorname{diag}_{e\in E}(y_e I_2),\quad
 C=-VAU,\quad H(y)=I-X(y)C,\quad R(y)=H(y)^{-1}X(y).
\]
For \(x=a+y\), we have \(T(x)=T(a)+UX(y)V\) and
\(D(x)=D(a)\det H(y)\). Call \(y\) regular when \(H(y)\) is invertible.
Then \(T(x)AU=UH(y)\), so \(BU=AUH(y)^{-1}\). Using
\(H(y)^{-1}=I+R(y)C\) gives
\begin{equation}\label{eq:columns}
 \boxed{\quad BUX(x)=AU\bigl[X(a)+R(y)(I+CX(a))\bigr].\quad}
\end{equation}
Thus columns \(i,j\) of \(B\) multiplied by the full weight \(x_{ij}\)
are affine in \(R(y)\). By symmetry the three weighted products
in \eqref{eq:quadratic} are
\[
 (x_{ij}B_{ji})(x_{k\ell}B_{\ell k}),\qquad
 (x_{ij}B_{\ell j})(x_{k\ell}B_{ik}),\qquad
 (x_{ij}B_{kj})(x_{k\ell}B_{i\ell}).
\]
Hence \(Q_u(a+y)=f_u(R(y))\) with \(\deg f_u\le2\). The same \(C\) works for all \(u\).

\newpage
\section{One grid for all orientations}\label{sec:grid}
A base point \(a\) can be found by the bounded coefficient rank
algorithm~\cite[Algorithm~1 and Proposition~4]{M}. Each edge coefficient
has rank two. Over \(F\) the algorithm ends at a point of maximum rank,
using the common center theorem with \(d=2,h_0=1\). If a perfect matching
exists, its indicator witnesses full rank. Otherwise \(D\) vanishes
everywhere and we may return any orientation. Assume henceforth
that \(D(a)\ne0\).

Use now the common center theorem~\cite[Theorem~3]{M} with \(d=h_0=2\).
Fix its support threshold \(L\) and finite test family \(\mathcal B\).
Let \(\alpha\) be the maximum test arity, \(h\) the larger of two and
the maximum test degree (empty maxima are zero), and
\(q=|\mathcal B|(m+1)^\alpha\). Take a grid \(\Gamma\) of consecutive
powers of \(t\) starting at \(1\), of size greater than
\((q+1)(2m+h(2m+1))\) as in~\cite[Eq.~(6)]{M}. We find a regular center
\(z\) such that, simultaneously for all polynomials \(f\) of degree at most two,
\begin{equation}\label{eq:hit}
\begin{aligned}
 &\exists\, y\ \text{regular},\quad f(R(y))\ne0\\
 &\qquad\Longleftrightarrow\
 \exists\, w\in S,\quad z+w\ \text{regular and } f(R(z+w))\ne0,
\end{aligned}
\end{equation}
where \(S\) consists of displacements supported on fewer than \(L\)
coordinates with nonzero entries in \(\Gamma\). From \(z=0\), scan \(S\)
for a regular \(z+w\) increasing the score of~\cite[Section~5]{M}.
The score counts nonzero test values on principal block subarrays of
\(C+CR(z)C\), with labels taken in increasing order.
It lies in \(\{0,\ldots,q\}\), so after \(q\) passes no improvement
is possible. Theorem~3 of~\cite{M} now gives \eqref{eq:hit}.

\begin{lemma}\label{lem:oracle}
A vector \(u\) satisfies \eqref{eq:rows} if and only if
\(P_u(a+z+w)=0\) for every \(w\in S\).
\end{lemma}
\begin{proof}
One direction follows from \eqref{eq:det}. For a violated row, take
\(y=\id_M-a\). This is regular and \(P_u(a+y)=1\), so
\(f_u(R(y))\ne0\). Apply \eqref{eq:hit} to \(f_u\). The resulting point
has both \(D\ne0\) and \(Q_u\ne0\), hence \(P_u\ne0\).
\end{proof}

We test all points by \eqref{eq:deletion}, including singular ones.
For example, on \(K_4\) with vertices \(0,1,2,3\), give edges
\(01,23,02,13\) weight one and the others zero. Two matchings
contribute to \(D\), but just one crosses. Thus \(D=0\) while
\(P_{(1,0,\mathbf0)}=1\). For prescribed \(b\), test \((1,0,b)\) and \((1,1,b)\).

\paragraph{Recovering a row.}
Given \(P_u(x)\ne0\), choose adjacent edges \(e,f\) of nonzero weight
if they exist. Either set \(x_e=0\), or force \(e\) by zeroing all
other edges incident to either endpoint of \(e\). The two evaluations
sum to \(P_u(x)\), since they partition the matchings by membership of
\(e\). Keep a nonzero one, using \eqref{eq:deletion} even at singular
points. At least one nonzero weight disappears. After at most \(m\)
steps the support is a matching containing a contributing perfect matching,
so it equals that matching \(M\) and \(r_M(u)=1\). This is a variant of
the self-reduction in~\cite[Theorem~3.7]{PS}.

\paragraph{Binary elimination.}
Start with the \(m+2\) columns of the identity. If a column \(v\) fails
Lemma~\ref{lem:oracle}, recover a violated row \(r_M\) and replace every
column \(w\) simultaneously by
\begin{equation}\label{eq:project}
 w+r_M(w)v.
\end{equation}
This linear map fixes every solution and sends \(v\) to zero. Zero
columns stay zero. After at most \(m+2\) updates the columns are solutions
and the resulting matrix fixes every solution. Hence a solution with
\(\lambda=1\) exists exactly when some final column has first bit one.
Return its edge bits, or report failure if there is no such column.

\newpage
\section{Running time and verification}\label{sec:verification}
\paragraph{Bit complexity.}
For each degree, the tests and support bound \(L-1\) in
\cite[Theorem~3]{M} are fixed. Take the smallest grid meeting both size bounds.
Each scan tries at most \((1+m|\Gamma|)^{L-1}\) displacements.
Thus all loops use polynomially many field operations, including
\(O((m+1)^2)\) determinants per evaluation of~\eqref{eq:deletion}.
Use \(r_M(w)=P_w(\id_M)\) in~\eqref{eq:project}.

Rank and center computations over \(\K\) use fractions of polynomial
degree~\cite[Sections~9.1--9.3]{M}. Each pass starts from the original
data and the cumulative displacement. Deletions preserve the degree bound.
After clearing denominators, every minor has polynomial degree. Elimination
with pivoting uses ratios of minors. Pivot products have polynomially many factors and the sums in~\eqref{eq:deletion} have polynomially many terms. Polynomial arithmetic
and Euclidean reduction over \(\F_2[t]\) therefore suffice with polynomially
many bits.

The same test lists work for every input size~\cite[Section~7.6]{M}.
Two fixed instruction trees, one per output, use dimensions, loop bounds
and buffer lengths built from \(n,m\) and constants by addition and
multiplication. We charge each table write, including references to earlier
data. A tape machine can scan the polynomially many cells of polynomial
bit length with polynomial overhead. This proves Theorem~\ref{thm:main}
for explicitly listed vertices and edges.

\paragraph{Formal verification.}
In \href{https://github.com/tomabou/math}{\texttt{tomabou/math}},
project \texttt{pfaffian-recognition}, Lean~4.28.0 checks
\texttt{Pfaffian.pfaffian\_recognition\_in\_p} in \nolinkurl{PfaffianRecognition/Main.lean}.
This covers signs, the common grid, both outputs, uniform generation of closed
programs over \(\F_2\) and polynomial bounds on generation, initialization,
execution and counter lengths. We use a four-column update for
\eqref{eq:quadratic}, the common center and arithmetic of~\cite{M} and
the determinant routine of~\cite[Section~6.1]{D}. Tape simulation is outside
Lean. Run \verb|bash scripts/verify.sh --cache --fresh|. The SHA-256 of
\texttt{docs/lean-sources.sha256} starts with \texttt{602649b80c04}.

\paragraph{Methodology.}
OpenAI Codex (GPT-6) assisted with the reduction, proofs, Lean formalization,
drafting, translation, typesetting and checks of references and builds.

\begingroup
\fontsize{9.5}{11.25}\selectfont

\endgroup
\end{document}